\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,top=27mm,bottom=28mm,headheight=14pt,headsep=12pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{fancyhdr}
\definecolor{ink}{RGB}{22,48,74}
\definecolor{sea}{RGB}{0,99,99}
\definecolor{rust}{RGB}{169,68,28}
\usepackage[unicode,breaklinks,colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\hypersetup{pdftitle={Overlaps of twelve-cycles in thrackles and edge-disjoint packings near the 6/5 bound},
 pdfauthor={Xidan Song},pdfsubject={Topological and extremal graph theory},
 pdfkeywords={Conway thrackle conjecture, cycle intersections, induced matching, computer-assisted proof}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Overlaps of twelve-cycles in thrackles\\[3pt]
and edge-disjoint packings near the $6/5$ bound\par}
\vspace{12pt}
{\large Xidan Song}\par
\small School of Computer Science, Wuhan University\par
\href{mailto:liuqingdamafen@whu.edu.cn}{\texttt{liuqingdamafen@whu.edu.cn}}
\enspace$\cdot$\enspace
\href{https://orcid.org/0000-0003-2612-6296}{ORCID 0000-0003-2612-6296}\par
\vspace{4pt}
28 December 2026\enspace$\cdot$\enspace Version 1\enspace$\cdot$\enspace
\href{https://doi.org/10.5281/zenodo.25721265}{doi:10.5281/zenodo.25721265}
\end{center}
\begin{abstract}
We prove that two distinct twelve-cycles in a thrackle share at most three edges. If they share at least two, the row sums of each cycle's crossing-sign matrix alternate between $1$ and $-1$, and the alternating sum of signs at cyclic distance two has absolute value at most eight. The proof combines path doubling with a finite search that excludes $\Theta(4,8,8)$ and checks selected restrictions of $\Theta(2,10,10)$. We also exclude $\Theta(4,4,12)$. Let $\nu$ be the maximum number of pairwise edge-disjoint copies of $\Theta(2,10,10)$ or $\Theta(3,9,9)$ in the original graph. For a thrackleable graph with $n\ge7$ vertices and $m$ edges we obtain $(87/2)\nu\ge168m-201(n-1)$. Consequently any sequence with $n\to\infty$ and $m/n\to6/5$ satisfies $\liminf \nu/n\ge2/145$. The packing argument uses a weighted induced matching in the dual of the parity embedding. We give a sixteen-pattern sufficient condition for lowering the coefficient to $91/76$ and leave that finite test open.
\end{abstract}
\noindent{\small\textbf{MSC 2020.} 05C10, 05C35, 05C38.\quad
\textbf{Keywords.} Thrackles, cycle intersections, discharging, induced matchings, computer-assisted proof.\par}

\section{Introduction}
A drawing of a finite simple graph on the sphere is a \emph{thrackle} if adjacent edges meet only at their common endpoint and every pair of independent edges crosses exactly once. Edges are simple arcs, avoid all other vertices, and meet in general position. We work with proper crossings. A point off the drawing may be removed to pass to the plane. Conway conjectured that a graph admitting such a drawing has at most as many edges as vertices.

The number twelve enters this problem through a limitation of face counting. Filkovi\'c~\cite[Theorems 1.1 and 1.2]{fil} proved that $m\le6(n-1)/5$ for $n\ge6$, with $n-2$ replacing $n-1$ for bipartite graphs with $n\ge12$. In the parity embedding the discharging argument pays for faces shorter than twelve from faces longer than twelve. A twelve-face breaks even. Subdividing every edge of a finite hexagonal grid patch once gives a family with density tending to $6/5$ in which adjacent bounded faces share paths of length two. These are examples for the face inequalities~\cite{houlberg,fil}. Their thrackleability is not assumed.

We study how the drawing restricts such contacts, first on the original cycles and then in the dual graph of the embedding. Write $\Theta(p,q,r)$ for three internally disjoint paths of the indicated edge lengths between two poles. Put
\[
 T_r=\Theta(r,12-r,12-r)\qquad (1\le r\le6).
\]
A copy of $T_r$ contains two twelve-cycles sharing a path of length $r$. The cycle on the two complementary paths has length $24-2r$. These lengths allow us to use small-cycle information on all three paths at once. Figure~\ref{fig:theta} shows the cases closest to the threshold.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,scale=0.94, every node/.style={font=\small}]
\foreach \xoff/\rr/\elln in {0/2/10,5.45/3/9,10.9/4/8}{
 \begin{scope}[xshift=\xoff cm]
 \foreach \h in {-1,1}{
  \draw[ink,thick] plot[domain=0:1,samples=60] ({4.1*\x},{\h*3.8*\x*(1-\x)});
  \pgfmathtruncatemacro{\nmid}{\elln-1}
  \foreach \i in {1,...,\nmid}{
    \fill[ink] ({4.1*\i/\elln},{\h*3.8*\i/\elln*(1-\i/\elln)}) circle (1.12pt);
  }}
 \draw[sea,line width=1.45pt] (0,0)--(4.1,0);
 \foreach \i in {0,...,\rr} {\fill[sea] ({4.1*\i/\rr},0) circle (1.55pt);}
 \node[above] at (2.05,0.96) {$\Theta(\rr,\elln,\elln)$};
 \ifnum\rr=4 \node[below,rust] at (2.05,-1) {excluded};
 \else \node[below,ink] at (2.05,-1) {sign restrictions};\fi
 \end{scope}}
\end{tikzpicture}
\caption{Three possible overlaps before applying the exclusions. The central path is common to the two twelve-cycles. The sketches show incidence only.}
\label{fig:theta}
\end{figure}

\pagebreak[4]
Orient a cycle of length $\ell$ along its traversal. Its sign $s(i,j)$ is $+1$ if the outgoing germs of edges $i$ and $j$, followed by their incoming germs in that order, occur counterclockwise at the crossing. The other sign is $-1$. Set $s(i,j)=0$ for equal or adjacent edges. Number the edges from zero, with indices modulo $\ell$. Put
\[
 r_i=\sum_j s(i,j),\qquad
 A(X)=\sum_{i=0}^{11}(-1)^i s(i,i+2)\quad\text{for }X=C_{12}.
\]
A twelve-cycle is \emph{ordinary} when $r_i=(-1)^i\sigma$ for a fixed $\sigma\in\{-1,1\}$. Both ordinariness and $|A|$ are invariant under changing the start, reversing traversal and reflecting the sphere.

\begin{theorem}[Overlap theorem]\label{thm:overlap}
Two distinct twelve-cycles in a thrackle that have a common edge intersect in a single path of at most three edges. If the path has at least two edges, both cycles are ordinary and both satisfy $|A|\le8$.
\end{theorem}

There are twelve-cycle drawings with $|A|=10$, including ordinary ones. The theorem excludes each from a two-edge contact, even when no restriction is imposed on the other cycle. We do not assert that a three-edge contact is attainable.

\begin{theorem}[Packing bound]\label{thm:mainpacking}
Let $G$ be a thrackleable graph with $n$ vertices and $m$ edges. Let $\nu(G)$ be the largest size of a family of pairwise edge-disjoint copies of $T_2$ or $T_3$ in $G$, allowing both types in the same family. Then
\[
 \frac{87}{2}\nu(G)\ \ge\ 168m-201(n-\chi),
\]
where $\chi=1$ for $n\ge7$, and one may use $\chi=2$ if $G$ is bipartite and $n\ge13$. In particular, every sequence with $n\to\infty$ and $m/n\to6/5$ satisfies $\liminf \nu(G)/n\ge2/145$.
\end{theorem}

The last assertion follows by dividing by $n$, since $168(6/5)-201=3/5$. Section~\ref{sec:packing} proves a stronger finite statement. It counts subgraphs of $G$ itself. An operation that shortens a common path can introduce an edge, so using it separately on many contacts need not produce a packing in $G$.

\paragraph{Relation to earlier work.}
The parity approach goes back to Lov\'asz, Pach and Szegedy~\cite{lps} and Cairns and Nikolayevsky~\cite{cn}. We use Woodall's path doubling~\cite{woodall} in the form proved by Filkovi\'c~\cite[Section 4.1]{fil}. Fulek and Pach~\cite{fp,fp2} used finite searches for small obstructions in density bounds. Counting adjacent decagons led to the coefficient $87/70$ in~\cite{song}. Here the matching in the dual gives an edge-disjoint family under a near-extremal hypothesis. No existence of graphs approaching $6/5$ is claimed.

TianSha's order-19 bipartite list~\cite{tian} includes $\Theta(4,4,12)$ and $\Theta(4,8,8)$ as T04 and T06. Its earlier records already report exclusions of $T_6,T_5,\Theta(5,5,9)$ and the graph $D(6,8,5)$ defined below. We include separate computations of these four cases. Houlberg's extremal constructions~\cite{houlberg} illustrate the roles of $\Theta(4,8,8)$ and $T_2$ at different density thresholds. The present exclusions do not give a strict improvement to the general $6/5$ coefficient.

\section{Cycles, path doubling and local records}\label{sec:local}
We use two conclusions of \cite[Theorem 1.1]{fil}. A connected thrackleable graph on at most 16 vertices contains at most one cycle. Two even cycles of lengths at least six with just one vertex in common cannot occur if their lengths sum to at most 22. All restrictions below use the original drawing unless a local operation is specified.

\begin{lemma}\label{lem:ear}
If two distinct twelve-cycles share an edge, their union is $T_r$ for some $1\le r\le6$, with their entire intersection equal to the common path.
\end{lemma}
\begin{proof}
Cut the second cycle at every visit to the first. Each resulting path is either a common edge or has its interior outside the first cycle and uses no common edge. A path of the latter kind, of length $j$, yields a connected subgraph on $12+j-1$ vertices with at least two cycles. Hence $j\ge6$. At most eleven edges are available outside the first cycle, so exactly one such path occurs. All other pieces concatenate to the common path.
\end{proof}

\begin{lemma}[Simultaneous shortening]\label{lem:trim}
In a drawing of $T_r$, $r\ge2$, retain any specified nonempty subpath of the common path, of length $q$. There is a drawing of $T_q$ preserving both twelve-cycles' internal signs and crossing orders under the natural identification of their edges.
\end{lemma}
\begin{proof}
Work in the union alone. From an end outside the specified subpath choose the terminal common edge $e=uv$ with $v$ a pole and $u$ of degree two. Apply the one-edge construction of \cite[Section 4.1, Fig.~6]{fil} from $u$ to $v$. It duplicates $e$ by a parallel copy $e'$ and splits $v$. Denote the two long-path edges at $v$ by $p$ and $q'$ so that $e,p$ meet at the old pole and $e',q'$ meet at its copy. Within the terminal disc the new crossings are precisely $(e,q'),(p,q'),(p,e')$. Each belongs to two different long paths. Restricting to either twelve-cycle leaves only its own connection in the disc. Along the strip the copy crosses each old transverse arc in the same order and with the same sign as the original. At $u$ the two copies are consecutive. Thus the old records of both cycles survive and $u$ is the new pole. Iteration from either end proves the claim.
\end{proof}

\begin{lemma}[Pole rotations]\label{lem:poles}
For three internally disjoint paths $P,B,C$ of lengths at least two and of the same parity, orient all three from the first pole to the second. Normalize by reflection so that the first counterclockwise rotation is $(P,B,C)$. The second rotation is the same when $|P|$ is odd and the reverse when $|P|$ is even.
\end{lemma}
\begin{proof}
Use the even cycle $P\bar B$, where the bar denotes reversal. Its planarization has a checkerboard colouring by winding number modulo two. The first and last edges of $C$ cross the cycle $|P|+|B|-2$ times each and every internal edge crosses it $|P|+|B|$ times. The sectors occupied by $C$ at the two poles therefore have the same colour. Along each edge of $P$ there are $|P|+|B|-3$ crossings with the rest of the cycle, an odd number. Thus a fixed colour changes local sides at each step along $P$. At the terminal pole the incoming and outgoing roles of $P$ and $B$ are interchanged, giving the stated rotations.
\end{proof}

\subsection{A check on four edges}
A record gives the cyclic orders at the original vertices, the signs on independent pairs and the order of crossings on each oriented edge. A comparison $(i;j,k)$ asks whether $j$ precedes $k$ along $i$. Deleting edges restricts all these data. For each four-edge set, list all possible signs and all permutations of the crossings on its edges. Subdivide the edges at crossings. Let $\alpha$ interchange the two darts of a subdivided edge and let $\rho$ rotate darts at each vertex according to the record. The number of face walks is the number of cycles of $\rho\alpha$.

\begin{lemma}\label{lem:quad}
A four-edge record respecting incidences is realizable on the oriented sphere precisely when the resulting counts satisfy $v-e+f=2$. Repeatedly discarding records inconsistent with fixed signs or comparisons, rejecting an empty table, and imposing each comparison having only one supported value cannot eliminate a drawing.
\end{lemma}
\begin{proof}
The planarization is connected since every pair of edges meets. Thickening the rotation system and capping the boundary circles yields a connected closed orientable surface with Euler characteristic $v-e+f$. When it is a sphere, the alternating germs at subdivision vertices recover the required transverse crossings. The converse follows from the sphere embedding. For propagation, a global drawing induces one row of every table and that row remains after each forced comparison, by induction.
\end{proof}
The use of small restrictions for the sphere case is related to the arrangement criterion in~\cite{jandhyala}. We use only necessity for restrictions of the whole graph. We never glue arbitrary locally supported rows to assert a positive realization.
\section{Cycle matrices and the four-edge overlap}\label{sec:enumeration}

The computation for $T_4$ uses two tables.  The two short cycles
$X=P\bar B$ and $Y=P\bar C$ have length 12, and $W=B\bar C$ has
length 16.  Every independent edge pair lies on at least one of
these cycles.  We first construct tables covering all possible
crossing signs of each cycle.  We then combine three entries at a
time, keeping their signs fixed as we test the compatibility of
their crossing orders.  The same method at length 14 gives
two further checks used below.

\subsection{Growing paths and recording forced comparisons}

Here $P_k$ denotes a path of $k$ edges.  The sign word of a
directed path or cycle lists the signs of independent pairs $i<j$
in lexicographic order, with $+1$ encoded by a one.  A full record
also lists, for each edge, the other edges that cross it in the
order in which it meets them.  We distinguish all edge labels and
both orientations of the sphere at this stage.

Start with one edge.  To append a new edge, draw a short initial
segment in the prescribed sector at its starting vertex.  Mark as
pending all earlier edges independent of the new edge.  While this
set is nonempty, consider every side of every segment on the boundary
of the face containing the free end, provided that the segment belongs
to a pending edge.  Cross that segment, remove its edge from the
pending set, and continue on the other side.  A bridge supplies two
separate sides.  An empty pending set ends the step.

More precisely, in the planarization each segment has two darts.
Writing $\alpha$ for the exchange of the darts of a segment and
$\rho$ for the counterclockwise successor at a vertex, we traverse
the face on the right by $\rho\alpha$.  At the chosen side, insert
a crossing with counterclockwise order given by the boundary
direction, the forward direction of the new edge, and their
respective opposites.  Thus the old edge followed by the new one
has positive sign exactly when the boundary dart agrees with the
old edge.  Every partial planarization is connected.  Its faces,
with the boundary sides separated, are discs, so the arc to any
chosen side can be drawn in the current face and the choice of side
specifies the extension up to isotopy there.  Conversely, exposing
a drawing in the prescribed order of its edges and then in order
along each edge recovers a branch of this recursion.

We use the same recursion for trees with three arms.  Order the
arm lengths nondecreasingly, put the arms in this counterclockwise
order at the centre, and grow each from the centre outwards.  When
starting the third arm, use the sector prescribed by this order.
The seven unordered partitions of nine into three positive arm lengths,
together with the path, give the following tables from
\texttt{t56/forced.cpp}.

\begin{center}
\begin{tabular}{lrr@{\qquad}lrr}
\toprule
Shape & Records & Words & Shape & Records & Words\\
\midrule
$P_9$ & $14\,006\,550$ & $20\,776$ & $(1,4,4)$ & $4\,974\,560$ & $12\,831$\\
$(1,1,7)$ & $4\,400\,034$ & $11\,142$ & $(2,2,5)$ & $5\,540\,884$ & $13\,150$\\
$(1,2,6)$ & $5\,298\,732$ & $13\,068$ & $(2,3,4)$ & $5\,054\,694$ & $12\,971$\\
$(1,3,5)$ & $5\,033\,720$ & $12\,958$ & $(3,3,3)$ & $4\,591\,004$ & $12\,788$\\
\bottomrule
\end{tabular}
\end{center}

For each word, retain every comparison along an edge $i$ of the
positions of two crossings with $j,k$ that holds in all its
records.  This can be done by marking both possible outcomes as
they occur.  An absent word rules out a drawing, as do opposite
forced comparisons on two restrictions.  To read a restriction in
table coordinates, account for each reversed edge in its incident
signs and reverse the order along that edge.  If matching the three
arms reverses the prescribed cyclic order, also negate all signs.
This last operation preserves every order along a directed edge.
These rules apply even when two arm lengths coincide, since we can
choose any one matching and use its actual parity.

\subsection{The twelve-cycle table}

\begin{proposition}\label{prop:census}
The realizable sign matrices of a directed, labelled $12$-cycle
number $42\,432$.  They form $886$ orbits under a change of origin,
reversal of traversal and reflection of the sphere.  All row sums
have absolute value one.  Precisely $96$ matrices in two orbits have
nonalternating row sums.
\end{proposition}

\begin{proof}
For a cycle of length $n$ write $W_i$ for its nine consecutive
edges starting at $i$, with indices modulo $n$.  We use this
window notation for the other cycle lengths below as well.  For $10\le n\le16$
every independent edge pair belongs to at least one such window,
since its shorter cyclic separation is at most eight.
The $20\,776$ path words each have 28 bits.  Place a word in
each window, reversing the sign of a pair whenever its indices
switch order after reduction modulo $n$.  Match the next word on
all previously assigned bits.  Recursing through the windows gives
exactly the matrices passing these sign tests.

At $n=12$ there are $85\,800$ such matrices.  For a matrix $S$ the
orbit consists of the matrices
\[
  S'_{ij}=\eta S_{a+\delta i,\,a+\delta j},
  \qquad a\in\mathbb Z/n\mathbb Z,\qquad \delta,\eta\in\{-1,1\}.
\]
For $\delta=-1$ the two edges are both reversed, so their direction
changes cancel.  This gives $1\,810$ candidate orbits.  The search
uses one member of each, minimizing the record count of its first
window and breaking ties lexicographically.

Grow the cycle again with every sign prescribed.  The last edge
avoids edge zero and, after meeting its last required crossing,
must reach the starting vertex within its current face.  This is
equivalent to seeing that vertex on the face boundary.  The following
optional rejection speeds up the search.  After completing edge $j$,
for $5\le j\le n-2$, trace a possible last edge backwards from the
starting vertex in the dual of the partial planarization.  Require
exactly one crossing of each edge $1,\ldots,\min(j,n-3)$ and no
other crossing, reversing signs for the backwards direction.
Allow repeated visits to a face.  Only at $j=n-2$ is the target
face prescribed, namely that of the current tip.  Deleting all other
unbuilt edges from a completion gives this walk, so its absence
precludes a completion.

The search in \texttt{census/enumerate.cpp} exhausts unsuccessful
branches and stops on the first witness for each successful orbit.
Of $900$ alternating candidate orbits, $884$ succeed, and of $910$
others, two succeed.  For each witness \texttt{census/verify.py}
checks the crossing permutations and reconstructs the entire
rotation system from them and the signs.  It counts the cycles of
the face permutation and checks Euler characteristic two.  Smoothing
opposite half-edges at every crossing restores the required drawing.
Expanding the successful orbits gives $42\,336$ alternating matrices
and $96$ others, with the stated row sums.  The table used below is
\texttt{census/signs12.txt}.
\end{proof}

\subsection{The two longer cycles}\label{enum:long}

For a path word $u$ let $f(u)$ be its number of records and $c(u)$
the least sign word under path reversal and reflection.  Use the
key $(f(u),c(u))$.  For $n=14,16$ we require the first window to
have minimum key among all windows of the cycle and to equal its
own canonical word $c(u)$.  This is possible by choosing a window
of minimum key and then choosing the direction of traversal and the
orientation of the sphere.  Each key is invariant under these
changes.  Ties may give several entries from one orbit.

For $n=14$ the window join of Proposition~\ref{prop:census} with
this normalization gives $334\,473$ entries.  Imposing all forced
window comparisons leaves $27\,782$.  Applying
Lemma~\ref{lem:quad} on the $\binom{14}{4}=1\,001$ four-edge sets
leaves $24\,298$.  The programs in \texttt{V/} and \texttt{t56/}
use this same covering table.

For $n=16$ we strengthen the join before closing the cycle.  The
following details specify the additional tests in \texttt{proof16/}.

\paragraph{Matching orders on eight edges.}
For every full $P_9$ record $R$ retain its prefix and suffix
records $l(R),r(R)$ on eight edges, renumbered starting at zero.
Delete from each retained edge any crossing with the omitted edge.
There are $292\,202$ distinct eight-edge records in this construction.
Two words $u,v$ may be consecutive if some
records $R,S$ of these words satisfy $r(R)=l(S)$.  For a middle
record $S$ put
\begin{align*}
 L_S&=\{u:\exists R\text{ of word }u,\ r(R)=l(S)\},\\
 R_S&=\{w:\exists Q\text{ of word }w,\ l(Q)=r(S)\}.
\end{align*}
For the middle word $v$ allow the union of $L_S\times R_S$ over
all its records $S$.  Thus a single middle record must work on
both sides of a triple.  We obtain $132\,184$ ordered pairs and
$831\,072$ ordered triples.  Restrictions of a drawing satisfy all
these tests, including those across the index origin.

\paragraph{Completing ten-edge paths.}
Consecutive windows $W_i,W_{i+1}$ specify the signs on a ten-edge
path except for $s(i,i+9)$.  For each ordered pair try both signs,
merge the window comparisons, and propagate over all $210$ four-edge
sets.  There are $12\,678$ pairs admitting neither sign, $50\,993$
admitting only the negative sign, the same number admitting only
the positive sign, and $17\,520$ admitting both.  Retain the set
of allowed signs with each pair.

\paragraph{Closing the sequence.}
Enumerate sequences of sixteen windows subject to the normalization
and the cyclic pair and triple tests.  For each $i$, the bit at
positions $(0,8)$ in $W_i$ must complement the bit at $(0,8)$ in
$W_{i+8}$.  Also, the sign at $(1,8)$ in $W_{i+8}$ is $s(i+9,i)$,
whose negative must be allowed by the pair starting at $i$.
For separations two through seven, all windows containing the pair
occur consecutively in cyclic order, so adjacent overlaps enforce
consistency.  These conditions cover all pairs.

As a pruning step, fix the first word and work backwards on the
directed graph of possible consecutive words, retaining words of at
least the first key.  Mark those that can reach the first word in
exactly $d$ steps, for $1\le d\le8$.  For $d\le6$ also store all
strings of the $d$ bits at $(0,8)$ along such a return, omitting
the final visit to the first word.  This is computed by prepending
the current bit to each string of an allowed successor.  Reject a
partial sequence if the remaining length or the required complementary
bits forbid every return.  Ignoring the triple test here only enlarges
the set of returns.

The program \texttt{scan.cpp} reconstructs the full matrix and checks
its sixteen projections at closure.  There are $10\,229\,991$ closed
sequences, of which $9\,690\,620$ have consistent forced comparisons.
Propagation on the $1\,820$ four-edge sets leaves $728\,069$ entries.

\begin{proposition}\label{enum:extensions}
The labelled sign matrices of the $14$- and $16$-cycles number
$1\,336\,028$ and $45\,622\,080$, respectively.  In both lengths
all row sums have absolute value one.  Up to the orbit action above,
their distribution by the number of indices $i$ with $r_i=r_{i+1}$
is as follows.
\begin{center}
\begin{tabular}{crrrr}
\toprule
Length & Zero & Two & Four & Total orbits\\
\midrule
$14$ & $23\,788$ & $87$ & $0$ & $23\,875$\\
$16$ & $709\,733$ & $3\,083$ & $29$ & $712\,845$\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}

\begin{proof}
The preceding tests give coverage.  For the reverse inclusion, branch
on an undetermined comparison and propagate on four-edge sets containing
it until a complete order is found.  This produces a witness for
each candidate.  A separate check covers all $24\,298$ entries at
length 14 and all $728\,069$ at length 16.  The programs
\texttt{V/check14.py} and \texttt{proof16/audit.cpp} match each
witness to its input and verify the full rotation system as in
Proposition~\ref{prop:census}.  This positive check uses no inference
from failure of the order search.  Grouping the matrices by the orbit action gives the displayed
counts.  At length 16 the orbit key is the least cyclic list of
forward signs at distances two through eight over all traversals
and reflections.  For length 16 the two occurrences of each
antipodal pair have opposite signs, and the list recovers the whole
matrix.  All these orbits at length 16 have size 64.  At length
14 we use the actual orbit sizes.
\end{proof}

\subsection{Assembling the three cycles}

For two directed paths $D,E$ between the poles, let $k,\ell$ be
their lengths, and $S$ the matrix of $D\bar E$, with indices from
zero and $n=k+\ell$.  In path orientations the three blocks are
\[
 S_{i,j},\qquad S_{n-1-i,n-1-j},\qquad -S_{i,n-1-j},
\]
respectively for pairs within $D$, within $E$ and from $D$ to $E$.
Only independent pairs are used.  For the three cycles $X,Y,W$,
require equality of the two copies of each internal block.  The
remaining three blocks are disjoint and complete the assignment
of signs to the graph.  Every drawing yields one of these assignments,
since all tests above retain its cycle restrictions.  The exclusions
use only coverage, so the positive witness computations for the
long cycles are logically separate.

\begin{proposition}\label{prop:T4}
The graph $T_4=\Theta(4,8,8)$ is not thrackleable.
\end{proposition}

\begin{proof}
Orient the graph as in Lemma~\ref{lem:poles}.  In a representative
of an orbit for $W$, the poles are an unordered pair of opposite
vertices.  Choose the pole with index $p$ in $0,\ldots,7$ as the
left pole.  Call the forward half $B$ and the backward half $C$.
These choices only rename the poles and the two long paths.  Test
both the given matrix and its negative to allow for the orientation
needed at the left pole.  This gives sixteen tests per orbit without
requiring a trivial stabilizer.  Explicitly the blocks on $B,C$
and between them are
\[
 S_{p+i,p+j},\qquad S_{p-1-i,p-1-j},\qquad -S_{p+i,p-1-j}
 \qquad\text{(indices modulo 16)}.
\]
The other orientation negates all three blocks.

The six blocks in the order $P,B,C,PB,PC,BC$ have lengths
$3,21,21,30,30,62$.  Group the twelve-cycle table first by the
internal eight-edge word and then by the three bits on $P$.  There
are $2\,756$ different eight-edge words.  If $b,c$ are the two
eight-edge words specified by $W$ and $m(b,t)$ counts the entries
with key $(b,t)$, this placement contributes
\[
                    \sum_{t\in\{0,1\}^3}m(b,t)m(c,t)
\]
assignments.  For each $t$ take the full Cartesian product of the
two lists to supply $PB,PC$.  The direct sum of products in
\texttt{t4/inventory.cpp} checks the size of the enumeration, using
complete cyclic rows as a second orbit representation.

Test every nine-edge simple path up to path reversal, and at each
pole every tree formed by three positive initial lengths in the
three incident paths summing to nine.  The latter give $22$ choices
per pole, since the length on $P$ ranges from one through four.
There are $48$ paths and $44$ trees.  Each local word is a selection
of bits with fixed complements.  The implementation first checks
some of these words for membership in their tables, and then imposes
all $92$ tests including the forced comparisons.  The projections
are affine over $\mathbb F_2$, so checking the zero vector and each
of the $167$ unit vectors suffices to check the bit maps against the
direct projections.  Finally propagate on all $\binom{20}{4}=4\,845$
four-edge sets.  The following counts are for the successive stages
in \texttt{t4/}.
\begin{center}
\begin{tabular}{lr}
\toprule
Stage & Count\\
\midrule
Orbits for $W$ & $712\,845$\\
Pole placements with orientation & $11\,405\,520$\\
Placements with a nonempty product & $11\,147\,360$\\
Assignments from the products & $1\,505\,650\,054$\\
After all nine-edge tests & $4\,182\,235$\\
After four-edge propagation & $0$\\
\bottomrule
\end{tabular}
\end{center}
The assignment count includes multiplicities across placements.
A drawing would survive every stage, which proves the claim.
\end{proof}

\paragraph{Direct checks of the longer overlaps.}
For $T_5$ use the $14$-cycle table for $W$ expanded over all labels
and reflections.  For $T_6$ all three tables are the labelled
twelve-cycle table.  Group by the three internal words and keep
the least triple under reversal of all paths with exchange of the
poles and permutations of paths of equal length.  An odd permutation
requires a reflection to restore the left rotation.  Exchanging poles
requires a reflection precisely for $T_6$.  Both corrections combine
by parity.  Retain all interpath choices for each selected triple,
including those related by a stabilizer.  Applying the same local
tests, now $98$ paths and trees combined in each case, gives the
following check in \texttt{t56/}.
\begin{center}
\begin{tabular}{lrr}
\toprule
Stage & $T_5$ & $T_6$\\
\midrule
Labelled assignments & $2\,504\,835\,044$ & $196\,135\,304$\\
After internal triple normalization & $633\,929\,240$ & $16\,369\,078$\\
After all nine-edge tests & $691\,083$ & $17\,654$\\
After four-edge propagation & $0$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
Running $T_6$ without normalization also gives zero survivors.
The two direct checks avoid the sixteen-cycle table.

\subsection{The obstruction with path lengths five, five and nine}

\begin{proposition}\label{prop:V}
The graph $V=\Theta(5,5,9)$ is not thrackleable.
\end{proposition}

\begin{proof}
Here $P,B$ are the two paths of length five and $C$ has length
nine.  Read $X=P\bar B$ as a ten-cycle.  Among the $1\,648$ matrices
passing the nine-edge window test, use the transformations of edge
indices
\[
            i,\qquad 4-i,\qquad 9-i,\qquad 5+i \pmod {10},
\]
negating the signs in the last two cases.  These transformations
are generated by exchanging the poles and exchanging the paths
of length five, with reflection in the second operation by
Lemma~\ref{lem:poles}.  The resulting $424$ representatives reduce
to $392$ upon imposing window comparisons and four-edge propagation.

For each such matrix, adjoin a single edge of $C$ and enumerate
its signs against $X$.  The first edge avoids edges $0,9$, the last
avoids $4,5$, and an interior edge meets all ten.  Apply the path
and four-edge tests within each restriction, saving the comparisons
they force.  The seven interior positions have identical restrictions
after relabelling.  The two remaining cycles are read as $P\bar C$
and $B\bar C$.  Match their internal five-edge words to $X$ and
require their 28 bits internal to $C$ to agree.  Take every compatible
pair in the expanded fourteen-cycle table.  The successive counts
from \texttt{V/theta.cpp} are
\begin{center}
\begin{tabular}{lr}
\toprule
Stage & Count\\
\midrule
Compatible pairs & $538\,020\,618$\\
First and last edge tests & $29\,039\,884$\\
All individual edge tests & $14\,314\,108$\\
Merged comparisons and all $49$ nine-edge paths & $1\,951\,914$\\
All $3\,876$ four-edge sets & $0$\\
\bottomrule
\end{tabular}
\end{center}
Every drawing restricts to each of the individual tests and supplies
a common crossing order, so no drawing exists.
\end{proof}

\section{A two-edge contact with one prescribed cycle}\label{sec:extreme}

For $T_2$ the third cycle has length twenty. We can avoid a table of
twenty-cycles when one of the twelve-cycles has an extreme value of
$|A|$. The idea is to look at its two incident edges from the remaining
path, then use the same information with the cycles interchanged.

\begin{proposition}\label{prop:extreme}
In a thrackle of $T_2$, neither twelve-cycle has $|A|=10$.
\end{proposition}

\begin{proof}
Summing over the list of Proposition~\ref{prop:census} gives the following distribution. The entries count labelled matrices, retaining both reflections.
\begin{center}
\begin{tabular}{lrrrrrr}
\toprule
$|A|$ & 0 & 2 & 4 & 6 & 8 & 10\\
\midrule
Ordinary & $2\,240$ & $8\,736$ & $14\,736$ & $11\,824$ & $4\,560$ & $240$\\
Other & 0 & 0 & 0 & 0 & 0 & $96$\\
\bottomrule
\end{tabular}
\end{center}
The last column consists of five ordinary orbits and two others. No
matrix has $|A|=12$. An orbit of unrooted matrices alone does not
specify which two edges are shared. We keep the shared edges in
positions zero and one. Let $P,B,C$ have lengths $2,10,10$, respectively.
We can put the prescribed cycle first, $X=P\bar B$, by exchanging
the two long paths and reflecting if necessary. Write $Y=P\bar C$.
With the prescribed pole rotations, pole exchange followed by reflection
acts on $X$ as $s'(i,j)=-s(1-i,1-j)$, with indices modulo twelve. It is
a fixed-point-free involution on the last column, as checked by
\texttt{extreme/roots.py} and \texttt{extreme/audit.py}. This leaves
120 ordinary and 48 other first matrices. Throughout the search
the second cycle may use \emph{any} of the $42\,432$ entries.

\paragraph{One new edge.}
Use $X_0,\ldots,X_{11}$ in cycle orientation. Thus $P=X_0X_1$ and
$B_j=-X_{11-j}$, where the minus denotes reversal. Number $C_j$
by $12+j$, in path orientation, for $0\le j<10$. The prescribed
counterclockwise rotations at the two poles are now $(0,11,12)$
and $(1,21,2)$. When we add one new edge $e$, its signs against
$X$ are described by the mask
\[
 m_i(e)=[s(e,X_i)>0]\quad(0\le i<12).
\]
A bracket is one if the condition holds and zero otherwise. Entries
for incident edges are fixed to zero. We enumerate all remaining bits.

One auxiliary table is for a seven-edge path and one edge disjoint
from it in the abstract graph. Start by crossing the extra edge with
the first path edge in each of the two possible orientations, then
grow the remaining six path edges as in Section~\ref{sec:enumeration}.
The initial planarization is connected. Truncation to this first
crossing and reversal of the growth argument show coverage.
The $25\,901\,240$ records give $42\,736$ distinct sign words. Again
we store all comparisons common to a word. Each interior edge of $C$
allows twelve seven-edge windows of $X$. Each end edge allows four,
since the path must avoid the two incident edges of $X$. This gives
104 restrictions in all. There are also 52 nine-edge simple paths up
to reversal and $\binom{22}{4}=7\,315$ four-edge sets in $T_2$.

Apply the available restrictions on $X$ and then on $X$ with the
one new edge, recording forced comparisons together with each surviving
mask. A table for a single interior edge serves all eight interior
edges after relabelling. None has an endpoint on $X$, and the
orientation of the added edge is the same in each use.

\paragraph{Two end edges.}
For every first matrix $S$ in the twelve-cycle table, compute a list
$\mathcal R(S)$ of triples
\[
 (M,N,d)=\bigl(m(C_0),m(C_9),[s(C_9,C_0)>0]\bigr).
\]
Combine a pair of end masks with either value of $d$, subject to
the signs on the two ends and $P$ occurring together in an entry
for $Y$. Combine their forced comparisons. Test all nine-edge paths
and four-edge sets now available, and repeat the tests on the old and
new edge sets three times. Stopping propagation early can only leave
more candidates. The resulting $42\,432$ lists contain $615\,638$
triples in total. A drawing induces a triple in its own list, as
every rejection used a necessary restriction.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\foreach \i in {0,...,10} {
 \pgfmathsetmacro{\z}{1.08*sin(18*\i)}
 \coordinate (B\i) at (\i,\z);
 \coordinate (C\i) at (\i,{-\z});}
\foreach \i [evaluate=\i as \j using int(\i+1)] in {0,...,9}{
 \draw[ink,line width=0.8pt] (B\i)--(B\j);
 \draw[ink,line width=0.8pt] (C\i)--(C\j);}
\draw[sea,line width=1.3pt] (0,0)--(10,0);
\foreach \i in {0,9}{
 \pgfmathtruncatemacro{\j}{\i+1}
 \draw[rust,line width=1.5pt] (B\i)--(B\j);
 \draw[rust,line width=1.5pt] (C\i)--(C\j);}
\foreach \i in {0,...,10}{
 \fill[ink] (B\i) circle(1.25pt);
 \fill[ink] (C\i) circle(1.25pt);}
\fill[sea] (5,0) circle(1.55pt);
\node[above] at (2.5,0) {$X_0$};
\node[above] at (7.5,0) {$X_1$};
\node[above] at (5,1.08) {$\bar B$ along $X$};
\node[below] at (5,-1.08) {$C$ in path order};
\node[rust,above] at (.4,.32) {$-X_{11}$};
\node[rust,above] at (9.6,.32) {$-X_2$};
\node[rust,below] at (.4,-.32) {$C_0$};
\node[rust,below] at (9.6,-.32) {$C_9$};
\end{tikzpicture}
\caption{The end edges used in both orientations of the search. The
indices on $X$ increase from right to left along the upper path.}
\label{fig:rims}
\end{figure}

\paragraph{Using the second list.}
After exchanging $B,C$ and reflecting, the new first matrix is $-S_Y$,
where $S_Y$ denotes the matrix of $Y$ in its original orientation.
For $(M',N',d')\in\mathcal R(-S_Y)$ the following entries are fixed
by $X$:
\[
 M'_1=[s(X_{11},X_1)>0],\qquad
 N'_0=[s(X_2,X_0)>0],\qquad
 d'=[s(X_2,X_{11})<0].
\]
Further, for $0\le j<10$ one needs
\[
 M'_{11-j}=m_{11}(C_j),\qquad N'_{11-j}=m_2(C_j).
\]
Indeed the reflected sign between $B_0$ and $-C_j$ is
$-s(B_0,-C_j)=s(C_j,X_{11})$. The second identity uses $B_9$
instead. The same convention of zero for incident pairs applies.
Thus looking up the list in the other direction enforces signs at
every step, even when the step is far from a pole.

\paragraph{Completion.}
Arrange the second matrices and their list entries in a prefix tree
in the order
\[
 C_0,C_9,C_1,C_8,C_2,C_7,C_3,C_6,C_4,C_5 .
\]
A branch gives the signs of the next edge against $P$ and earlier
edges of $C$, as well as the two required mask entries just derived.
For each compatible mask try all forced comparisons and the newly
completed restrictions. We add a sign test on nine-edge trees meeting
both long paths. There are 134 such connected edge sets in $T_2$.
They can be generated by taking either the entire short path and
prefixes from both ends of the long paths, or one pole and prefixes
of the incident paths including zero or one edge of $P$. A tree
meeting both long paths must meet a pole, and any path joining the
poles within nine edges is $P$. These alternatives therefore cover
the sets. The program \texttt{pair/grow.cpp} grows each tree in
its prescribed rotation. We use the restrictions having at least
two edges of $C$. Switching the poles or interchanging the long paths
requires a reflection, and doing both requires none.
After the last edge, propagate again over all four-edge sets.

\begin{center}
\begin{tabular}{lrrrr}
\toprule
First matrix & Roots & Roots reaching final test & Inputs to final test & Left\\
\midrule
Ordinary, $|A|=10$ & 120 & 8 & $3\,032$ & 0\\
Other, $|A|=10$ & 48 & 1 & 131 & 0\\
\bottomrule
\end{tabular}
\end{center}
A drawing would follow the branch given by its two actual cycle
matrices and its incident masks, and every comparison forced on
that branch would hold in the drawing. The zero final counts
exclude it. The terminal sign words, each of length 206, are stored
in \texttt{extreme/}. A second implementation, \texttt{independent.py},
discards all search states, recovers the path comparisons from the
words and filters the four-edge rows afresh. It rejects all $3\,163$
words in one pass. This check shares the source path tables with
the search.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:overlap}]
Lemma~\ref{lem:ear} gives the common path. If its length is at least
four, keep four of its edges by Lemma~\ref{lem:trim}, contradicting
Proposition~\ref{prop:T4}. If it has length at least two, keep two
edges instead. The two cycles retain their signs, so
Proposition~\ref{prop:extreme} excludes the last column of the
distribution for either cycle. All remaining matrices are ordinary
and have $|A|\le8$.
\end{proof}

\subsection{The additional short-cycle inputs}

Let $U=\Theta(4,4,12)$, $V=\Theta(5,5,9)$ and let $D(p,q,j)$ consist
of disjoint cycles of lengths $p,q$ joined by a path of $j$ edges
whose internal vertices avoid both cycles. Put $D_0=D(6,6,6)$ and
$D_1=D(6,8,5)$.

\begin{lemma}\label{lem:small}
None of $U,V,D_0,D_1$ is thrackleable.
\end{lemma}
\begin{proof}
Proposition~\ref{prop:V} gives the exclusion of $V$. The certificates
in Appendix~\ref{app:short} prove the exclusions of $U$ and $D_1$.
In $D_0$, double the final edge of the joining path towards one of
the cycles, splitting its endpoint on that cycle. The two incident
cycle edges are now joined via the original edge and its duplicate,
so the cycle gains two edges and the joining path loses one. The
result would be a drawing of $D_1$ by \cite[Section 4.1]{fil}.
\end{proof}
\section{Packing pairs of twelve-cycles}\label{sec:packing}

Let $\nu=\nu(G)$ be the maximum size of a family of pairwise
edge-disjoint subgraphs of $G$, each isomorphic to $T_2$ or $T_3$.
The subgraphs may share vertices and need not be induced.
In particular, we count copies in the original graph before any doubling.
Throughout this section we take $\chi=1$ for $n\ge 7$, with the option
of taking $\chi=2$ for a bipartite graph with $n\ge 13$.

In each connected component with more edges than vertices, remove leaves
successively. We call the resulting graph a core. Fix a thrackle drawing
and take the parity embedding of each core. In these embeddings let
$a$ and $b$ count unordered pairs of distinct $12$-faces sharing exactly
two and exactly three edges, respectively. Let $x$ count the $12$-faces
belonging to none of these pairs. All three counts are summed over the
cores. By Theorem~\ref{thm:overlap}, $x$ includes every $12$-face
whose boundary has $|A|=10$.

\begin{theorem}\label{dens:packing}
For every thrackleable graph with the above parameters,
\begin{align}
 \frac{87}{2}\nu &\ge 168m-201(n-\chi)+\frac{79}{29}x,
       \label{dens:first}\\
 44\nu &\ge 168m-201(n-\chi)+\frac{3a+120x}{44},
       \label{dens:second}\\
 41\nu &\ge 183m-219(n-\chi)+\frac{135x-8b}{41}.
       \label{dens:third}
\end{align}
\end{theorem}

The proof has two parts. First we bound the excess in the edge count
by a weighted count of $12$-faces. Then we extract an induced matching
in a subgraph of the dual. The second step uses the embedding to control
how many pairs of cycles can compete for an edge.

\subsection{A face inequality}

Work first with a single core, using $n,m$ for its counts and
$\chi$ for the Euler characteristic of its parity embedding.
The embedding uses the cyclic orders of the drawing and one half-twist
on each edge band. Capping the boundary curves gives the sphere for a
bipartite core and the projective plane otherwise. We recall the
following facts from \cite[Lemmas 4.4--4.5 and Proposition 4.6]{fil}.
The $f=m-n+\chi$ faces have even lengths at least six with sum $2m$.
Faces of length at most $16$ have distinct simple cycle boundaries.
Faces whose lengths sum to at most $22$ are vertex-disjoint, and the
lengths across any edge sum to at least $24$.

Let $z$ count the $12$-faces and $Z$ the edges with exactly one
side on a $12$-face.
\begin{lemma}\label{dens:payment}
For $1/6\le\theta\le1$ and $\lambda=9/2+3\theta$,
\begin{equation}\label{dens:charge}
 (10\lambda+1)m-(12\lambda+1)(n-\chi)\le z-\theta Z.
\end{equation}
\end{lemma}

\begin{proof}
Call the faces of lengths $6,8,10$ short and those of length at least
$14$ long. For a long face $F$ of length $d$, record one pair $(p,s)$
for each distinct short neighbour, with $p$ its length and $s$ the
number of sides of $F$ opposite it. Thus identical pairs may occur
more than once. Since the short boundary is simple, $1\le s\le p$.
We have $p+d\ge24$. The further caps on $s$ from
\cite[Proposition 4.6]{fil} are
\[
\begin{array}{c|cccc}
(d,p)&(14,10)&(16,8)&(16,10)&(18,6)\\ \hline
s\ \text{at most}&5&4&6&3.
\end{array}
\]

Write $t(F)$ for the number of sides of $F$ opposite $12$-faces.
We claim
\begin{equation}\label{dens:space}
 t(F)\le E_F:=d-\sum_{(p,s)}(s+12-p).
\end{equation}
Indeed, for two distinct faces of lengths $p,q\le12$ with $p\le10$,
the graph distance between their boundaries is at least
$\omega(p)+\omega(q)$, where $\omega(p)=6-p/2$.
The cycles are disjoint, and a shortest joining path of length $\ell$
would give, by doubling, two cycles of lengths $p+2\ell$ and $q$
meeting at just one vertex. By \cite[Lemma 4.3 and Theorem 1.1(b)]{fil},
$p+2\ell+q\ge24$.

Mark each side along $F$ opposite a face of length at most $12$
by the identity of that face. Between consecutive marks of different
identities reserve $\omega(p)$ intervening unmarked sides at the first
end and $\omega(q)$ at the second. This is possible by the distance
bound if either face is short, and both reservations are empty otherwise.
When at least two identities occur, each short neighbour thereby accounts
for at least $2\omega(p)$ reserved sides in addition to its marked sides.
If there is just one identity and it is short, use $s+12-p\le12\le d$.
The other cases are immediate. This proves \eqref{dens:space} even
when the walk around $F$ repeats vertices.

Assign $F$ a budget of $\lambda(d-12)$. Its bill is
\[
 1+\theta E_F+\sum_{(p,s)}P_d(p,s),\qquad
 P_d(p,s)=
 \begin{cases}
 \dfrac{s}{p}\bigl(1+\lambda(12-p)\bigr)&p=6,8,\\[3pt]
 s+\theta c_s &p=10,\ d=14,\\
 s+\theta s &p=10,\ d>14,
 \end{cases}
\]
where $(c_1,\ldots,c_5)=(1,2,2,2,3)$.
Each short $p$-face receives at least $1+\lambda(12-p)$ in total.
For $p=6,8$ this follows by summing $s$ over its long neighbours.
For $p=10$ the required amount is $10+6\theta$. Reductions from
$10+10\theta$ occur only at neighbours with $d=14$ and $s\ge3$.
Their sum in units of $\theta$ is at most four. Indeed, each reduction
is at most two, and if there are at least three reductions their sum
is at most $10-3\cdot2$ since $c_s\ge2$ for $s\ge3$.

We now check the budget. For $d\ge26$, each
$P_d(p,s)/(s+12-p)$ is at most $(1+6\lambda)/12$ by $s\le p$,
and so is $\theta$. Thus the bill is at most
$1+d(1+6\lambda)/12\le\lambda(d-12)$, using $\lambda\ge5$.

For $14\le d\le24$, omit the following impossible lists.
\begin{enumerate}
\item A pair $(10,5)$ at $d=14$ gives $V$, and a pair $(8,4)$ at
$d=16$ gives $U$. Indeed, the long boundary is simple and has only
$9$ or $12$ edges outside the short cycle, respectively.
Each excursion off that cycle has length at least $18-p$ by
\cite[Lemma 4.5]{fil}, so there is just one excursion.
\item For a list consisting of $(6,s),(6,t)$ with $d-s-t=12$,
there must be two transitions between these short neighbours,
each of length six. Likewise, for a list $(6,s),(8,t)$ with
$d-s-t\in\{10,11\}$, there are two transitions of length at least
five and at least one has length five. Here a transition runs along
the face between consecutive sides marked by different short
neighbours, ignoring the marks of $12$-faces. The distance bound
shows that a transition attaining the minimum is a shortest joining
path, so the two cases give $D_0$ and $D_1$, respectively.
\end{enumerate}
All four subgraphs are excluded by Lemma~\ref{lem:small}.

The following table gives the maximum remaining bill at both endpoints.
To reproduce a row, start with the empty list and append pairs in
nondecreasing lexicographic order, allowing repetition. Use the bounds
on $p,s$ above and maintain $\sum(s+12-p)\le d$. Evaluate every
prefix, including the empty one. The two count columns are before
and after the omissions. All entries are obtained by rational
arithmetic (\texttt{pack/payments.py}).
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$d$ & Lists & Retained & $\theta=1/6$ & $\theta=1$\\
\midrule
14&40&32&10&15\\
16&162&146&$205/12$&$105/4$\\
18&492&485&$109/4$&$121/3$\\
20&954&940&39&59\\
22&1683&1674&$143/3$&71\\
24&2914&2910&58&$259/3$\\
\bottomrule
\end{tabular}
\end{center}
The endpoint budgets are $5(d-12)$ and $15(d-12)/2$.
For each individual list the bill and budget are affine in $\theta$,
so the budget suffices on the entire interval.

Summing over long faces, we obtain
\[
 f-z+\theta Z+\lambda\sum_{F\ \mathrm{short}}(12-d(F))
 \le\lambda\sum_{F\ \mathrm{long}}(d(F)-12).
\]
Thus $f-z+\theta Z\le\lambda(2m-12f)$. Substitution of $f=m-n+\chi$
proves \eqref{dens:charge}.
\end{proof}

\subsection{Induced matchings in the dual}

Keep the $12$-faces in the dual and merge parallel edges to obtain a
simple graph $J$. There are no loops because each such face has a
simple boundary. By Theorem~\ref{thm:overlap}, adjacent faces in $J$
share a single path of length $r\in\{1,2,3\}$. Assign the edge joining
them weight $w=r-1$, retaining edges of weight zero.
For a vertex $u$ of $J$, put $k_u=\deg_J(u)$ and
$h_u=\sum_{v\sim u}w_{uv}$. Then $k_u+h_u\le12$ and
$h_u\le 2k_u$, so $0\le h_u\le8$. Exactly $x$ vertices have $h_u=0$.
Since $J$ embeds in the sphere or projective plane, $|E(J)|\le3z$.
Consequently
\begin{equation}\label{dens:weights}
 H:=\sum_{e\in E(J)}w_e=a+2b,\qquad
 12z=2|E(J)|+2H+Z,\qquad H\ge3z-Z/2.
\end{equation}

For $uv\in E(J)$ let $D_{uv}$ be the sum of weights of all edges
with at least one endpoint in $N_J(u)\cup N_J(v)$, counting each
edge once. This includes $uv$ itself. Put
$C=\sum_{uv\in E(J)}w_{uv}D_{uv}$.
Independently assign each positive-weight edge an exponential random
variable with rate equal to its weight. Select it if its value is
strictly smallest among the positive-weight edges counted in $D_{uv}$.
The probability of selection is $w_{uv}/D_{uv}$.
The selected edges form an induced matching in $J$, since even a
zero-weight edge between two endpoint sets precludes simultaneous
selection. Their corresponding copies of $T_2$ or $T_3$ are edge-disjoint
in $G$. Indeed, a shared primal edge would force two of the four
faces to coincide or to be adjacent. Taking expectations and using
Cauchy--Schwarz, we obtain, for $H>0$,
\begin{equation}\label{dens:race}
 \nu\ \ge\ \sum_{w_e>0}\frac{w_e}{D_e}\ \ge\ \frac{H^2}{C}.
\end{equation}

\subsection{Bounding the total weight of conflicts}

We prove
\begin{equation}\label{dens:conflict}
 C\le Mz+(B+2L)\sum_u(6-k_u)-2\delta a-\eta x
\end{equation}
for each of the three rows below. The first row gives the best
bound when no information on the frequencies of $T_2,T_3$ is available.
\begin{center}
\begin{tabular}{crrrrr}
\toprule
Function & $M$ & $B$ & $L$ & $\delta$ & $\eta$\\
\midrule
$F$ & $261/2$ & 2 & 18 & 0 & $237/2$\\
$G$ & 132 & 2 & 18 & $3/2$ & 120\\
$J_0$ & 135 & 0 & 20 & 2 & 135\\
\bottomrule
\end{tabular}
\end{center}

All quantities in \eqref{dens:conflict} are additive over the
components of $J$. On a component of at most four vertices we have
$C\le H^2\le144$, whereas the right side contributes at least
$38\cdot3-2\cdot3=108$ per vertex, splitting the $2\delta a$ term
between the endpoints. Isolated vertices satisfy the bound directly.

Fix a component with at least five vertices. Cap the boundary circles
of a closed regular neighbourhood of the component to get a cellular
embedding. If there are $j$ circles and the complementary surfaces
of the neighbourhood in the original surface $S$ are $S_i$, the new
Euler characteristic is $\chi(S)+j-\sum_i\chi(S_i)\ge1$.
Indeed, each $S_i$ has a boundary component and Euler characteristic
at most one. Each facial walk has length at least three by simplicity,
as a two-step return would make the component a single edge.
Every triangular face is a simple triangle, and two faces cannot trace
the same triangle since this would force all three degrees to be two.
The number of corners on nontriangular faces is at most
\begin{equation}\label{dens:corners}
 \sum_{F:\ d(F)\ge4}4(d(F)-3)\le 2\sum_u(6-k_u),
\end{equation}
using $d\le4(d-3)$ for $d\ge4$ and Euler's formula.

For each edge $uv$ define
\[
 B_{uv}=w_{uv}+
 \sum_{s\in N_J(u)\setminus\{v\}}h_s+
 \sum_{s\in N_J(v)\setminus\{u\}}h_s.
\]
For $S'=(N_J(u)\cup N_J(v))\setminus\{u,v\}$, counting endpoints gives
\begin{equation}\label{dens:excess}
 B_{uv}-D_{uv}=
 \sum_{s\in N_J(u)\cap N_J(v)}h_s+
 \sum_{st\in E(J[S'])}w_{st}.
\end{equation}
We can deduct $h_s$ from $B_{uv}$ for every triangular face $uvs$,
and also deduct $w_{st}$ for every triangular face containing just one
of $u,v$ and having opposite edge $st$.

To justify both deductions simultaneously, the only possible repetition
in the second sum of \eqref{dens:excess} comes from two faces
$ust,vst$. In this case $s,t$ are common neighbours. The triangles
$uvs,uvt$ cannot both be faces. Otherwise at each of the four vertices
the three incident edges of this $K_4$ use all three pairwise sectors
between them, so the four vertices have degree three and form a whole
component. Hence at least one of $h_s,h_t$ is still available in the
first sum. Assign the repeated deduction to such an endpoint.
Even if several repeated deductions use the same endpoint, their
total weight is at most its weighted degree.

Multiply the resulting bound for $D_{uv}$ by $w_{uv}$ and sum over
edges. Write $p,q,r$ for the weights opposite $i,j,k$ in a triangular
face $ijk$. The first deduction contributes $ph_i+qh_j+rh_k$ on this
face. The second contributes
$p(h_i-q-r)+q(h_j-p-r)+r(h_k-p-q)$. Using
\[
 \sum_{uv}w_{uv}B_{uv}=\sum_{uv}w_{uv}^2+
 2\sum_{uv}h_uh_v-\sum_u h_u^2,
\]
we get
\begin{align}
 C\le {}&\sum_u\left(\frac12\sum_{v\sim u}w_{uv}^2+
                  (k_u-1)h_u^2\right)-\sum_{uv}(h_u-h_v)^2
          \notag\\
 &-2\sum_{ijk\ \mathrm{facial\ triangle}}
      (ph_i+qh_j+rh_k-pq-qr-rp). \label{dens:tri}
\end{align}

\subsection{Two local inequalities}

For a corner with incident weights $p,q$ and weighted degree $h$,
use a symmetric function $T_h(p,q)$ from the parameter table.
Here are the entries of $4F$ and $2G$, with columns indexed in both
blocks by $00,01,02,11,12,22$.
\[
\begin{array}{c|rrrrrr|rrrrrr}
 h&\multicolumn{6}{c|}{4F}&\multicolumn{6}{c}{2G}\\ \hline
 0& 0&-72&-72&-72&-72&-72& 0&-36&-36&-36&-36&-36\\
 1& 0& -2&-72&-72&-72&-72& 0& -1&-36&-36&-36&-36\\
 2& 0& -6& -8& -8&-72&-72& 0& -3& -4& -4&-36&-36\\
 3&10&-10&-16&-16&-18&-72& 2& -5& -8& -8& -9&-36\\
 4&14& -9&-24&-24&-30&-32& 4& -6&-12&-12&-15&-16\\
 5&10&-13&-34&-28&-42&-48& 2& -8&-16&-14&-21&-24\\
 6& 0&-21&-47&-40&-56&-64& 0&-12&-22&-20&-28&-32\\
 7& 0&-26&-50&-48&-64&-70& 0&-13&-25&-22&-32&-36\\
 8& 0&-30&-56&-56&-72&-72& 0&-15&-28&-28&-36&-36
\end{array}
\]
The third function is
$(J_0)_h(p,q)=\max\{-20,(p+q)^2/2-h(p+q)\}$.

For each triangle set $(X,Y,W)=(h_i,h_j,h_k)$. We have
\begin{align}
 &-2(pX+qY+rW-pq-qr-rp)
 -\tfrac12\bigl((X-Y)^2+(Y-W)^2+(W-X)^2\bigr)\notag\\
 &\hspace{22mm}\le T_X(q,r)+T_Y(p,r)+T_W(p,q). \label{dens:localtri}
\end{align}
For a vertex of degree $k$ let $w_1,\ldots,w_k$ be its incident weights
in cyclic order, $h=\sum_iw_i$, and $c$ the number of entries equal
to one. With $w_0=w_k$ for $k>0$, we have
\begin{equation}\label{dens:localvert}
 \frac12\sum_iw_i^2+(k-1)h^2+\sum_i T_h(w_i,w_{i-1})
 \le M+B(6-k)-\delta c-\eta\,\mathbf{1}_{h=0}.
\end{equation}

Here are exhaustive checks of the two finite domains, implemented in
\texttt{pack/verify.py} with both inequalities multiplied by four.
For \eqref{dens:localtri} loop over $X,Y,W\in\{0,\ldots,8\}$ and
$p,q,r\in\{0,1,2\}$, skipping only $q+r>X$, $p+r>Y$ or $p+q>W$.
All $9\,639$ remaining tuples satisfy the inequality for each function.
For \eqref{dens:localvert} loop over $k=0,\ldots,12$ and the ordered
tuples in $\{0,1,2\}^k$ with $k+\sum_i w_i\le12$. All $2\,031$ lists
satisfy the inequality for each function. As a check on the form of
\eqref{dens:localtri}, using the untruncated quadratic in $J_0$ makes
the right side minus the left side equal to
$\tfrac12\sum_{\mathrm{cyc}}((X+p)-(Y+q))^2$.

Allocate half the negative square in \eqref{dens:tri} to each
incident triangular face. No edge is used more than twice, so
discarding any unused negative terms gives an upper bound.
Apply \eqref{dens:localtri} on each triangle. All corner values
are at least $-L$. We can therefore include the remaining corners
at the cost of adding at most $2L\sum_u(6-k_u)$ by
\eqref{dens:corners}. Summing \eqref{dens:localvert} and using
$\sum c=2a$ now proves \eqref{dens:conflict}.

\subsection{From the matching to the packing bound}

\begin{proof}[Proof of Theorem~\ref{dens:packing}]
Still on a single core, let $P=H-3z+Z/2\ge0$.
Since $\sum_u(6-k_u)=2H-6z+Z$, the three versions of
\eqref{dens:conflict} give
\begin{align*}
 C &\le \tfrac{87}{2}(2H-3z+Z)-\tfrac{237}{2}x-11P,\\
 C &\le 44(2H-3z+Z)-3a-120x-12P,\\
 C &\le 41(2H-3z+3Z/2)+8b-135x-6P-37Z/2.
\end{align*}
In the last line we used $a=H-2b$.
Whenever $C\le K(2H-R)$ with $K>0$, we have $K\nu\ge R$.
This is immediate for $R\le0$. Otherwise $H>0$ and
\eqref{dens:race} gives $K\nu\ge H^2/(2H-R)\ge R$ by
$(H-R)^2\ge0$. Drop the nonpositive multiples of $P$ and the
last term $-37Z/2$, and apply this observation to the three lines.
It remains to lower-bound $3z-Z$ in the first two and
$3z-3Z/2$ in the third. These bounds follow from three times
\eqref{dens:charge} at $\theta=1/3$ and $\theta=1/2$, respectively.

Restoring a leaf increases $m$ and $n$ by one each, decreasing
the right sides of the claimed inequalities. The packings on the cores
can be combined. If there is at least one core, their Euler
characteristics sum to at least the global $\chi$. Every omitted
component has at most as many edges as vertices, so adding it only
decreases the right sides with $\chi$ fixed. If there are no cores,
$m\le n$ and $a=b=x=0$, so the assertions hold by the stated
thresholds on $n$.
\end{proof}

\begin{corollary}\label{dens:limit}
Along any sequence with $n\to\infty$ and $m/n\to6/5$,
\[
 \liminf\frac{\nu}{n}\ge\frac{2}{145}.
\]
If $b=o(n)$, the lower bound improves to $3/205$.
If $\nu/n\to 2/145$, then $x=o(n)$ and
$\limsup a/n\le44/435$.
\end{corollary}
\begin{proof}
Divide \eqref{dens:first}--\eqref{dens:third} by $n$ and use
$168\cdot6/5-201=183\cdot6/5-219=3/5$.
\end{proof}

Theorem~\ref{thm:mainpacking} follows from \eqref{dens:first} and Corollary~\ref{dens:limit}.

\begin{corollary}\label{dens:no-t2}
If $T_2$ is not thrackleable, then $51m\le61(n-\chi)$.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:trim}, excluding $T_2$ also excludes $T_3$.
Thus $H=0$ and \eqref{dens:weights} gives $z\le Z/6$.
Apply \eqref{dens:charge} at $\theta=1/6$ and extend from the
cores as in Theorem~\ref{dens:packing}.
\end{proof}
\section{A sufficient test on sixteen words}\label{sec:windows}

A restricted family of two-edge contacts already has positive linear
size at the limiting density. We describe it using just six signs
per cycle. This also gives a smaller target than the hypothesis of
Corollary~\ref{dens:no-t2}.

Orient the boundary $X$ of a twelve-face. At the start of edge $i$ let
$\varepsilon_i=1$ if the exterior of the face lies on the right in
the local rotation of the original drawing, and let $\varepsilon_i=-1$
otherwise. Here the exterior sector is the sector between the two
cycle germs complementary to the face corner. In the parity embedding
the half-twist on each edge gives $\varepsilon_{i+1}=-\varepsilon_i$.
Equivalently, along the planarization of $X$ the exterior sectors
all have the same checkerboard colour, since each edge has nine
internal crossings with $X$. For an isolated $T_2$ use the colour
occupied by the third path at the poles to define the exterior of
each cycle, as in Lemma~\ref{lem:poles}. This agrees with the facial
convention at a contact, since the third path leaves through the
exterior sector.

Set $a_i=\varepsilon_i s(i,i+6)$. Thus $a_{i+6}=-a_i$.
At the two-edge window $i,i+1$ read $a_i,\ldots,a_{i+5}$, writing
$1$ for positive and $0$ for negative. Reflection preserves the word.
On reversal, the exterior sign at the new start of an old edge $j$
is $-\varepsilon_{j+1}=\varepsilon_j$, and both crossing edges reverse.
The other reading is therefore $(a_{i+1-j})_{0\le j<6}$.
Let $\mathcal S$ consist of the following words.
\begin{center}
\begin{tabular}{llll}
\ttfamily 100100 & \ttfamily 100110 & \ttfamily 101000 & \ttfamily 101001\\
\ttfamily 101010 & \ttfamily 101011 & \ttfamily 101100 & \ttfamily 110000\\
\ttfamily 110001 & \ttfamily 110010 & \ttfamily 110011 & \ttfamily 110100\\
\ttfamily 110110 & \ttfamily 111000 & \ttfamily 111010 & \ttfamily 111100
\end{tabular}
\end{center}
A window is \emph{active} if its two edges belong to the same contact
between twelve-faces. Count an active window once for the pair,
even though it occurs on two faces. Call it marked if on either face,
in either direction, its word lies in $\mathcal S$. Let $\beta$
count marked windows over the cores.

\begin{proposition}\label{prop:windows}
With the conventions of Section~\ref{sec:packing},
\[
 76m-91(n-\chi)+5x\le 2\beta .
\]
Consequently, along any sequence with $n\to\infty$ and $m/n\to6/5$,
$\liminf\beta/n\ge 1/10$. If no drawing of $T_2$ has a word
in $\mathcal S$ on either cycle at its shared path, then
$76m\le91(n-\chi)$.
\end{proposition}
\begin{proof}
Three consecutive active windows on one face would share a common
neighbour, since consecutive windows share an edge. The contact
would have length at least four, contradicting Theorem~\ref{thm:overlap}.
For any six bits $u$, append their complement to form a cyclic string
of length twelve. Delete a position if the six bits read forward there
or backward from the next position lie in $\mathcal S$. Among remaining
positions at most five can be selected without a cyclic triple of
consecutive positions. To check this, run through all $64$ choices of
$u$ and all subsets $I$ of the twelve positions. Discard $I$ if it
meets a deleted position or contains $i,i+1,i+2$ modulo twelve.
The maximum size is three for four strings and five for sixty
(\texttt{bound/after4.py}).

There are $H=a+2b$ active windows. Every unmarked one contributes
two eligible positions, and $x$ faces contribute none. Hence
$2(H-\beta)\le5(z-x)$. By \eqref{dens:weights} this gives
$z-Z+5x\le2\beta$. Apply \eqref{dens:charge} with $\theta=1$,
then sum and restore the omitted vertices as before. For a graph
without cores use $m\le n$ and the stated thresholds. Dividing
by $n$ gives the limit since $76(6/5)-91=1/5$.

For a three-edge contact, shortening to either specified window
by Lemma~\ref{lem:trim} leaves the pole at the other end undisturbed.
Its exterior sector fixes the exterior signs everywhere on each
cycle. The word thus survives the shortening. Under the stated
hypothesis $\beta=0$, proving the last assertion.
\end{proof}

A pair contributes at most two marked windows, so the limit forces
at least $(1/20-o(1))n$ distinct pairs with marked windows. These
pairs need not be edge-disjoint. The archive contains an open test
for the hypothesis. For $X=P\bar B$ and first rotation $(P,B,C)$,
the exterior starts on the right. In the numbering of \texttt{T2.map}
the six signed literals are $(-5,23,-91,75,-58,41)$. Five clauses
restrict them to the displayed words. The resulting four-edge formula
has $134\,467$ variables and $689\,242$ clauses.
No unsatisfiability claim is made for it. In particular, $91/76$ is
a conditional coefficient.

\section{Scope of the computations}\label{sec:scope}
The cycle and path calculations are exhaustive searches with
replayable source code. Their correctness requires the coverage and
rejection arguments above as well as a correct implementation.
Positive rotation records can be checked separately by the face
permutation. The two exclusions in Appendix~\ref{app:short} instead
use propositional refutations and separate checks of the geometric
encoding. The finite inequalities of Section~\ref{sec:packing}
use only integer or rational arithmetic. The archive distinguishes
short consistency checks from full regeneration of the searches.
No part of the packing proof assumes the sixteen-word hypothesis.

\appendix
\section{Two certificates for the short-face argument}\label{app:short}

We prove the exclusions of $U=\Theta(4,4,12)$ and $D_1=D(6,8,5)$
used in Lemma~\ref{lem:small}. The latter also appears in the
order-18 computations of TianSha~\cite{tian}. We give a separate
certificate. In both cases we reduce the restriction to one cycle,
check that a drawing extending a retained restriction satisfies a
specified Boolean formula, and verify a refutation of that formula.
The reduction need only preserve the \emph{existence} of an extension.

\subsection{Normalizations and a move in a disc}

Number edges from zero. For $U$ orient all paths from the first pole
to the second, in successive blocks $0,\ldots,3$, $4,\ldots,7$ and
$8,\ldots,19$. The distinguished cycle $C$ traverses the first block
forwards and the second backwards. Its vertices in this traversal are
$v_0,\ldots,v_7$ with poles $v_0,v_4$. The prescribed counterclockwise
rotations of outgoing germs, up to reflection of the drawing, are
$(0,4,8)$ and $(3,19,7)$, as in Lemma~\ref{lem:poles}.

For $D_1$ take the three consecutive edge blocks in the order of the
walks
\[
  (0,1,\ldots,5,0),\qquad (0,6,7,8,9,10),\qquad
  (10,11,\ldots,17,10).
\]
Here $C$ is the six-cycle. The rotations at vertices $0$ and $10$
can be fixed to $(0,5,6)$ and $(10,11,18)$ by independently reversing
the two cycle labellings.

Colour the faces of the planarization of $C$ by parity of intersection
with $C$, taking the initial right sector to have colour zero. The
first edge leaving $C$ starts in this sector. It crosses $C$ an even
number of times, six for $U$ and four for $D_1$. Each subsequent edge
outside $C$ crosses it an even number of times as well. Thus every
vertex off $C$ lies in a face of colour zero. On the cycle edge in
position $i$, the right sector after $t$ crossings has colour
$i+t\bmod 2$, since each cycle edge has an odd number of crossings
with the rest of $C$.

Suppose a face of colour one is a triangle with three crossing
corners on three pairwise independent edges. We may interchange the
two corner crossings on each of the three edges, keeping all signs,
and still have an extension. Indeed, in a piecewise linear realization
of the planarized map, enlarge the closed triangle by a thin collar to
a disc. The triangle contains no graph vertex, and the collar can avoid
all vertices and all other crossings. Each further edge meets the
triangle boundary an even number of times and at most three times.
Hence each participating edge gives a single proper arc of the disc.
The six ends of the three principal arcs alternate in the order
$ABCABC$. Place them on a circle as ends of three diameters and
perturb one diameter to realize the other triangle order. Place the
remaining ends generically in their prescribed boundary gaps, in their
original order, and draw chords. Pull back by an orientation-preserving
disc homeomorphism matching all ends. Each original pair of arcs met
at most once, so endpoint alternation determines whether they crossed,
and the directed ends determine the sign. Orders on extra strands may
change. On $C$ only the stated three comparisons change. This is a
directed move, applied only at the indicated colour.

\subsection{Coverage of the cycle restrictions}

A complete cycle record gives the crossing signs and the ordered list
of crossing partners along every directed edge. Starting with the first
edge, trace a path prefix, keeping the initial corner marked. At the
free end one may start the next edge once all crossings required of
the current edge have occurred. For each next crossing try every
occurrence on the boundary of the incident face of a segment whose
edge still has to be crossed, including both sides of bridges. Continue
on the opposite side and close the last edge at the marked corner
only if it lies in the current face. Truncating any drawing in reverse
order proves coverage. The resulting sets for $C_6$ and $C_8$ have
respectively $16$ and $5\,088$ labelled records. A second enumeration
in the dumbbell certificate tries all insertion slots and signs, checking
the Euler characteristic at each prefix with the free tip retained
until closure. Both procedures yield the same record sets.

For $U$ relabel the octagon with origin $v_0$ or $v_4$ and either
traversal direction, reflecting the sphere for the reverse direction
to preserve the prescribed sector. These four choices act freely on
the $64$ sign matrices, as checked by explicitly applying the four
permutations with their sign conventions. Fix the $16$ sign
representatives listed in \texttt{U.c8.cubes}. Their $1\,272$ records
are reduced as follows. In groups $1,5,7,9$ keep all records. In
every other group follow directed moves until none is available.
The moves leave the sign representative unchanged. For each input the
certificate records a particular path, so termination of a general
rewriting procedure is unnecessary. Counts in the middle columns
below are \emph{per group}.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Group numbers & Before moves & Retained & Groups\\
\midrule
$1,5,7,9$ & 62 & 62 & 4\\
$2$ & 62 & 5 & 1\\
$11,14,15$ & 62 & 6 & 3\\
$3,4,6,8$ & 97 & 18 & 4\\
$10,12,13,16$ & 97 & 12 & 4\\
\bottomrule
\end{tabular}
\end{center}
The counts of representatives using $0,1,2,3,4$ moves are
$391,442,364,74,1$. The check in \texttt{auditA} traces the
normalization and move sequence for all $5\,088$ original records.
It tests the face, colour and crossing exchanges at each step.

For $D_1$ there are $16$ directed moves on the $16$ six-cycle
records. Each decreases the number of colour-one faces by one.
The terminal rows in \texttt{c6.txt}, numbered from one, are
$4,5,9,16$. Mirroring and reversing both cycle labellings preserves
the two rotations and exchanges $4$ with $16$ and $5$ with $9$.
On the six-cycle this reverses the partner list on old edge $i$,
relabels it as edge $5-i$, and replaces each partner $j$ by $5-j$.
Reflection and reordering the two indices cancel in the upper
triangle of the sign matrix. We retain rows $4,5$ and allow all
octagon restrictions, since moves on the six-cycle could have changed
the latter.

\subsection{Checking the implication from drawings to clauses}

The primary bits are the signs for independent pairs $i<j$ and
the comparisons of two crossings $j<k$ along edge $i$, in that
order and lexicographically within each block. True means positive
sign or $j$ before $k$, respectively. The first block of clauses
of each formula is audited directly on the four-edge records of
Lemma~\ref{lem:quad}. All sixteen $U$ formulas use the same initial
block. The counts below are for one copy of each block.
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
Graph & Primary bits & Auxiliary bits & Clauses & Four-sets & Types\\
\midrule
$U$ & $2\,791$ & $84\,579$ & $445\,736$ & $4\,845$ & 61\\
$D_1$ & $2\,339$ & $66\,658$ & $351\,440$ & $3\,876$ & 63\\
\bottomrule
\end{tabular}
\end{center}

For clarity, each auxiliary bit has a \emph{single} proposed value
across all restrictions. Process auxiliary indices $v$ in increasing
order. Collect clauses with largest variable $v$. If the first four
are the usual four ternary clauses for $v=a\mathbin{\mathrm{XOR}} b$
in the order tested by the verifier, keep those four for defining the
value. Otherwise keep the entire collection. Set $v$ true when in
some kept clause containing $+v$ all remaining literals are false.
This depends only on earlier indices. The verifier then checks
\emph{every} original clause, including all defining clauses. After
recursive substitution its supporting edge set must have size at
most four. Enlarge this set to four edges as needed, preferentially
completing a partially present three-edge star, and check the clause
on every legal row of that restriction with the prescribed rotations.
There are $32\,002$ and $31\,204$ legal rows summed over types for
$U$ and $D_1$ respectively. Every drawing supplies a legal row for
each check. The common functions of primary bits therefore satisfy
all these clauses simultaneously.

\paragraph{External edges.}
For the remaining clauses, use the original faces of the distinguished
cycle. A crossing trace follows a dual walk across specific boundary
segments, using every required edge label exactly once. The direction
of crossing a segment specifies the sign. Repeated face visits are
allowed. For interior traversals discard two complete transits of the
same edge in the same face if their four ends alternate on the
boundary walk. Such transits must intersect in the face disc, contrary
to simplicity. At an attached end, start in the prescribed sector
and check the Euler characteristic after inserting the entire new
edge. These are necessary tests. Record selectors are assigned in
index order by conjunction of their lower-index requirements in
binary implications. All selector clauses are then checked on the
retained records, including the implications used to choose values.

For $U$ enumerate both end edges separately, traversing edge $19$
backwards from its pole and then restoring its direction. Each
nine-edge restriction must have $35$ vertices, $61$ segments and
$28$ faces after planarization. For each retained cycle row take
the Cartesian product of its two end tables. The selector checks
cover $42\,443$ products in total. Give the starting sector height
zero and increase height by one on crossing an oriented cycle
segment from right to left, decreasing it in the other direction.
This integer potential exists by algebraic intersection on the sphere.
The other pole sector also has height zero in all the checked records.
For an interior path edge start in any even-height face and cross
each of the eight labels once. The audit retains $782\,340$ interior
walks across the $391$ rows. Each path vertex has one height code
common to its incident edges. Use the following ordered lists of heights. Assign codes in
increasing order from zero, with one bit for two values and two
bits for three values.
\[
\begin{array}{ll}
  \text{Group numbers} & \text{Heights in code order}\\
  3,4,6,8 & 0,2\\
  2,5 & 0,2,4\\
  \text{all other groups} & -2,0,2 .
\end{array}
\]
For each clause on heights and crossing signs, the checker finds
one path edge on whose full trace table the clause is true.
The actual drawing uses a trace in each table, with consistent
heights and signs. The extra clauses, including the cycle and
selector constraints, number $548\,992$ across all sixteen formulas.

For $D_1$ encode the actual colour-zero face of each vertex
$6,\ldots,17$ by three bits. For a reproducible ordering, the
$t$th segment of six-cycle edge $i$ has number $4i+t+1$ with $t$
starting at zero. Use negative numbers for reverse traversal and
order the faces by least signed segment on their right-face boundary
walks. Index the colour-zero faces from zero. Only the active
six-cycle row constrains its own block of face bits. For rows $4,5$
there are respectively $4,5$ first-edge records and $48,120$
distinct transitions for an unattached edge, each transition recording
its end faces and six signs. Cross the first-edge records with every
one of the $64$ internal octagon sign matrices. This checks $1\,684$
selector clauses. The other $22\,582$ clauses are checked on the
corresponding edge transitions, sharing the face code at common
vertices. The resulting formula has $69\,144$ variables and
$375\,706$ clauses.

\subsection{Refutations and replay}

The geometric audits read the actual DIMACS clauses supplied to the
proof checkers. For each formula the archive stores a sequence of
lemma additions and deletions. A separate program reconstructs
positive unit-propagation hints. To verify an addition, falsify
the proposed clause, then use the indicated active clauses in order,
each forcing one literal until the last gives a conflict. Hence the
proposed clause follows from the active formula. Deletions preserve
satisfiability, and the final empty clause proves unsatisfiability.
Both \texttt{rup.cpp} and \texttt{lrat-check.c} check the reconstructed
proof. The numbers of additions are $6\,391\,631$ in total for the
sixteen formulas of $U$ and $503\,802$ for $D_1$. Thus neither
graph has a drawing extending a retained row. The coverage argument
proves both asserted exclusions.

From the certificate root, full replay uses the following commands
in writable copies, with assertions enabled.
\begin{verbatim}
(cd support/U  && python3 -B certify.py --jobs 1 --unguided)
(cd support/D1 && bash verify.sh)
\end{verbatim}
The index for reconstructing hints is optional. Its use can change
the hints without changing the formulas or the conclusion. An audit
restricted to geometry omits the refutation step.

\section*{Data, code and provenance}
The source, finite tables, regeneration programs and proof files
accompany this article under
\href{https://doi.org/10.5281/zenodo.25721265}{doi:10.5281/zenodo.25721265}.
The paths in the paper are relative to the \texttt{verification/}
directory. For the proof format and checking software see
\cite{cruz,drat}. The accompanying README lists the entry points,
dependencies and the scope of each check.

The author directed the research, including the choice of the
twelve-cycle overlap problem and the objective of improving the
density bound. OpenAI ChatGPT and Codex were used extensively to
develop mathematical arguments, write and run the search and
verification programs, analyse their output, and draft the English
manuscript. The computational checks do not constitute a formal
verification of the entire argument.

\smallskip
\noindent\small Copyright \textcopyright\ 2026 Xidan Song.
This work is licensed under
\href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}.
Third-party software retains its own licence.

\noindent\textbf{Correspondence.} Xidan Song, School of Computer Science,
Wuhan University.\\
\href{mailto:liuqingdamafen@whu.edu.cn}{\texttt{liuqingdamafen@whu.edu.cn}}
\enspace$\cdot$\enspace
\href{https://orcid.org/0000-0003-2612-6296}{ORCID 0000-0003-2612-6296}.
\end{document}